\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,hmargin=1.05in,vmargin=1in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,xcolor}
\usepackage[round,authoryear]{natbib}
\usepackage{hyperref,bookmark}
\definecolor{ink}{HTML}{163854}
\definecolor{sea}{HTML}{006859}
\hypersetup{pdftitle={Sharp entropy contraction for recombination},
pdfauthor={Joshua Nunley},colorlinks=true,citecolor=sea,linkcolor=ink,urlcolor=sea}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\1}{\mathbf 1}
\newcommand{\Pp}{\mathbb P}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\allowdisplaybreaks[1]
\newcommand{\E}{\mathbb E}
\newcommand{\KL}{D}
\newcommand{\HH}{\mathsf H}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\begin{document}
\title{Sharp entropy contraction for recombination}
\author{Joshua Nunley}
\date{December 2026}
\maketitle
\begin{abstract}
Recombination copies disjoint groups of coordinates from independent samples and hides the grouping. We compute the largest fraction of total correlation that can survive, over initial laws with varying marginals. For each subset count how many different samples it uses. The expected number of repeated uses, divided by the subset size minus one, gives the answer after maximizing over subsets. The formula holds at every generation and every time of the continuous flow. It gives the exact entropy production constant even on strictly positive inputs.

When the coefficient lies strictly between zero and one, no law attains it. We determine all possible limits of nearly optimal laws. Requiring marginal masses at least $\eps$ reduces the coefficient by order $1/\log(1/\eps)$ on fixed alphabets. For independent choices of parents a single tagged lineage gives the entropy profile, including the transition from equal to unequal parent weights.
\end{abstract}
\section{How much dependence survives?}

Arrange four sites in a square. To produce one record, copy the two rows from independent samples with probability $3/5$. Otherwise do the same with the two columns. Only the resulting record is observed. What is the largest fraction of the initial dependence that can remain after one update? After two?

Write $p$ for the initial joint law, $p_B$ for its marginal on sites $B$, and $\pi=\bigotimes_i p_i$ for the product of the single-site marginals. Measure dependence by total correlation
\[
             T(p)=\KL(p\Vert\pi)=\sum_i H(p_i)-H(p).
\]
Here $H$ is entropy and $\KL$ is relative entropy, both in nats. For the square the answers are $2/3$ and $9/25$. One generation favors dependence shared by all four sites. Two favor a single row. Thus neither testing pairs alone nor squaring the one-step answer gives the two-step answer.

\subsection{The model and result}

Let $V$ have $n\ge2$ sites, each with a fixed finite alphabet of size at least two. Let $w$ be any probability distribution on partitions of $V$. Given a draw $P$ independent of the data, use a fresh independent record with law $p$ for each block. The output laws with the partition fixed and with it forgotten are respectively
\[
           p^P=\bigotimes_{B\in P}p_B,\qquad
           R_w p=\sum_P w_P p^P.
\]
These laws all have the original site marginals. Write $k_P(S)$ for the number of blocks meeting $S$. For $D\subseteq V$ put
\begin{equation}\label{eq:c}
 c_D=\max_{\substack{S\subseteq D\\|S|\ge2}}
          \frac{|S|-\E k_P(S)}{|S|-1},
  \qquad c=c_V=c(w),
\end{equation}
taking zero for an empty maximum. A maximizing set always means a set of size at least two attaining $c$.

\begin{theorem}\label{th:sharp}
For any partition law,
\[
                  \sup_{p:T(p)>0}\frac{T(R_wp)}{T(p)}=c(w).
\]
The same holds with strictly positive inputs, or with two symbols per site. The coefficient is less than one exactly when every pair is separated with positive probability.
\end{theorem}

We vary the marginals in this supremum. Fixing them can change the answer even on two sites. If two bits are kept together with probability $b$ and separated otherwise, then $c=b$. With both marginals prescribed fair the sharp fraction is $b^2$. Indeed the correlation $r$ becomes $br$, and the total correlation is
\[
   \tfrac12\big[(1+r)\log(1+r)+(1-r)\log(1-r)\big]
   =\sum_{\ell\ge1}\frac{r^{2\ell}}{2\ell(2\ell-1)}.
\]
Integrate the power series for the derivative and extend by continuity. The ratio is at most $b^2$, approached as $r\to0$.

Section~\ref{sec:limits} specifies exactly where sharp sequences can accumulate. Section~\ref{sec:time} computes the coefficient for every time, the best exponential with prefactor one and the instantaneous entropy production constant. Section~\ref{sec:tag} treats independent choices of parents.

\subsection{Prior results}

For two-parent recombination, \citet[Theorems 1.1, 1.2 and Corollary 1.3]{CS} established sharp static entropy inequalities in four models, bounds on entropy production and exponential convergence. Their static constants are $1-c(w)$ for those laws. They already use tests with rare events in the production problem. \citet[Theorems 1.12 and 1.13]{CP} give bounds for more general laws, including a large-time bound with the pair-separation exponent. We work with the nonlinear equation. We obtain no production constant for its finite-particle approximation.

\citet{Zhao}, a preprint posted on 8 December 2026, before the first version of this paper, proves Theorem~\ref{th:sharp}, including strictly positive inputs, and the exact profile \eqref{eq:finite} in continuous and discrete time. It also proves the entropy production constant and the best exponential rate in \eqref{eq:rate}, and the large-time bounds of Section~\ref{sec:time} with the same constants. These results appeared there first. Zhao works on standard Borel spaces, shows that the constants stay the same for some prescribed marginals, for example nonatomic ones, and deduces that the four lower bounds of \citet[Theorem 1.1]{CS} are sharp. We keep to finite alphabets and, apart from the two fair bits above, to varying marginals. Not in that preprint are Theorem~\ref{th:limits} on limits of sharp sequences and marginal floors with the estimate \eqref{eq:quant} behind it, the description of all changes of maximizer, Theorem~\ref{th:tag} on independent choices of parents, and the quantum versions.

The static input for arbitrary partitions follows from \citet[Lemma 3.10]{AK} on polymatroids, also related to \citet[Theorem 11]{H}. We include a proof in the form used here. The representation by an ancestral partition is classical. See \citet{BBS,BB,BBSu}. Our calculation gives an exact coefficient even after the partition is hidden, then applies it to the full ancestral law.

\citet{CLL} and \citet{KS} study total variation cutoff. The entropy fraction permits starting laws with arbitrarily small total correlation. Its transition need not occur at the total variation cutoff. The occupancy calculation in Section~\ref{sec:tag} uses the familiar allocation of samples among leaves of a weighted tree, as in the theory of multiplicative cascades \citep{Bertoin}.

\section{Hiding the partition}

For a set function $h$ put
\[
   T(h)=\sum_i h(\{i\})-h(V),\qquad
   L_P(h)=\sum_{B\in P}h(B)-h(V).
\]
A function is normalized if $h(\varnothing)=0$. It is submodular if
$h(A)+h(B)\ge h(A\cup B)+h(A\cap B)$.

\begin{lemma}[Static comparison]\label{lem:static}
For every normalized submodular $h$,
\begin{equation}\label{eq:static}
                     \E L_P(h)\ \ge\ (1-c)T(h).
\end{equation}
\end{lemma}
\begin{proof}
Adding a modular function $S\mapsto\sum_{i\in S}d_i$ changes neither side. We may therefore suppose $h$ increasing by taking all $d_i$ sufficiently large. We give the conditioning argument behind the normal minorant of \citet[Lemma 3.10]{AK}.

Write $e_S(A)=\1_{\{A\cap S\ne\varnothing\}}$. For $h=e_S$ the claim follows from \eqref{eq:c}, with both sides zero for $|S|\le1$. It suffices to find a nonnegative combination of these functions below $h$ and equal to it on all singletons and on $V$.

If all singletons have value zero, subadditivity gives $h=0$. Otherwise choose a site $i$ of positive value. Split
\[
  h(A)=h_0(A)+g(A),\qquad
  h_0(A)=h(A\cup\{i\})-h(\{i\}).
\]
The normalized increasing submodular $h_0$ vanishes on $\{i\}$ and is at most $h$ by subadditivity. Induct on the number of positive singleton values. The remainder $g$ is increasing by diminishing increments, with $g(\varnothing)=0$ and $g(V)=g(\{i\})$. Thus
\[
  \max_{j\in A}g(\{j\}) =
       \int_0^{g(V)} e_{\{j:g(\{j\})\ge t\}}(A)\,\dd t
\]
with zero for the empty maximum. This finite sum of threshold layers is at most $g$, with the required equalities. Add it to the minorant of $h_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sharp}]
Take $h(A)=H(p_A)$ and $Q=R_wp$. By the chain rule and \eqref{eq:static},
\begin{equation}\label{eq:split}
     T(Q)+J=\E T(p^P)=T(p)-\E L_P(h)\le cT(p),
     \qquad J=\sum_{P:w_P>0} w_P\KL(p^P\Vert Q).
\end{equation}
Here $J$ is the mutual information between the sampled partition and the output.

Fix $S$ attaining $c$. Put a single common Bernoulli bit of parameter $u\in(0,1/2]$ at its sites, with constant observations elsewhere. Write $h_2(u)$ for the bit entropy. Then $T(p)=(|S|-1)h_2(u)$ and the output given $P$ uses exactly $k_P(S)$ independent bits. Thus there is equality in the inequality of \eqref{eq:split}.

We need $J$ small \emph{relative} to $T(p)$. Sample $n$ parent bits in advance, even when some are unused. The event that all are zero has probability $(1-u)^n$ independent of $P$. Reveal the event to the observer. On it the output is constant. Off it the available information about $P$ is bounded by $H(w)$. Therefore
\begin{equation}\label{eq:hide}
           0\le J\le [1-(1-u)^n]H(w)\le nuH(w).
\end{equation}
Since $h_2(u)\ge u\log(1/u)$, the ratio approaches $c$. For fixed $u$ an arbitrarily small mixture with the uniform law gives full support, with arbitrarily small change of the ratio by continuity. Finally $c=1$ means some nonsingleton stays in one block almost surely, equivalently some pair does.
\end{proof}

The same argument allows arbitrary randomization at a site conditional on its bit, independent across sites, provided the bit is recoverable from that observation. Outside $S$ use independent samples from fixed marginal laws. The input and output total correlations are unchanged because the extra conditional entropies cancel. Indeed, conditional on the output bits, the sites use their individual kernels independently, even after forgetting $P$. The partition information also stays the same.

\section{Where sharp sequences live}\label{sec:limits}

Call $p_m$ sharp if $T(p_m)>0$ and $T(R_wp_m)/T(p_m)\to c$. The alphabets and $w$ are fixed. Let $c_\eps$ denote the supremum with every single-site atom of mass at least $\eps$.

\begin{theorem}\label{th:limits}
Suppose $0<c<1$.
\begin{enumerate}
\item Every limit of a sharp sequence is a product law. A product law $\pi$ is such a limit if and only if some maximizing $S$ has the following property. For each $i\in S$, at least one letter has zero $\pi_i$-mass. These limits can all be reached with full-support inputs.
\item There exist constants $0<C_1\le C_2<\infty$ such that, for all sufficiently small $\eps>0$,
\[
          \frac{C_1}{\log(1/\eps)}
          \ \le\ c-c_\eps\ \le\
          \frac{C_2}{\log(1/\eps)}.
\]
\end{enumerate}
In particular the unrestricted supremum is never attained in this range.
\end{theorem}

The mechanism is that forgetting the partition costs little only if the output is close to a product in Hellinger distance. With marginal lower bounds this controls relative entropy. Where some letters become rare, one must first remove the dependence carried by the sites with those letters.

\subsection{The cost of regular sites}

Write $\HH(p,q)=\|\sqrt p-\sqrt q\|_2$. It decreases under marginalization by Cauchy--Schwarz, and
$\HH(p,q)^2\le \KL(p\Vert q)$ by $-\log x\ge 2(1-\sqrt x)$. We also use
\begin{equation}\label{eq:reverse}
 p\le Mq \quad\Longrightarrow\quad
 \KL(p\Vert q)\le(2+\log M)\HH(p,q)^2 .
\end{equation}
Indeed $y^2\log(y^2)-y^2+1$ vanishes to second order at one and has second derivative $4+4\log y\le4+2\log M$ on $(0,\sqrt M]$. Extend the bound to zero by continuity and sum with $y=\sqrt{p/q}$ over the support of $q$.

\begin{lemma}\label{lem:quant}
Suppose $c<1$ and $p_i(x)\ge\eps$ for every letter at each site outside $D\subseteq V$, where $0<\eps\le1$. There is a constant $B=B(w,n)$ such that for $Q=R_wp$ and $J$ in \eqref{eq:split},
\begin{equation}\label{eq:quant}
              T(Q)\ \le\ c_D T(p_D)+B(2+n\log(1/\eps))J.
\end{equation}
\end{lemma}

\begin{proof}
Let $F_P(p)=p^P$. The maps $F_P$ are idempotent and compose by common refinement, as seen by taking the block marginals of a product. Each has Hellinger Lipschitz constant at most $\sqrt n$. In fact the affinity $\sum_x\sqrt{p(x)q(x)}=1-\HH(p,q)^2/2$ multiplies on products, so the squared distance of products is bounded by the sum over factors. Use marginal contraction on each factor.

For each $P$ of positive weight,
\[
  \HH(Q,F_P Q)\le(1+\sqrt n)\HH(Q,p^P)
            \le (1+\sqrt n)\sqrt{J/w_P}.
\]
Apply all supported maps successively to $Q$. Their common refinement is the singleton partition since $c<1$, so the final law is the product $\pi$ of the site marginals. Each prefix of this composition again has Lipschitz constant at most $\sqrt n$. By commutativity, the step adding $F_P$ is bounded by $\sqrt n\,\HH(Q,F_P Q)$. Thus
\begin{equation}\label{eq:hell}
 \HH(Q,\pi)\le A\sqrt J,\qquad
 A=\sqrt n(1+\sqrt n)\sum_{P:w_P>0}w_P^{-1/2}.
\end{equation}

Put $\rho=Q_D\otimes\pi_{V\setminus D}$. Then
$\HH(\rho,\pi)=\HH(Q_D,\pi_D)\le\HH(Q,\pi)$ and
$Q\le\eps^{-n}\rho$. Hence
\[
 T(Q)=T(Q_D)+\KL(Q\Vert\rho)
     \le T(Q_D)+4A^2(2+n\log(1/\eps))J .
\]
Marginalizing the output simply restricts the partition to $D$, so Theorem~\ref{th:sharp} gives $T(Q_D)\le c_D T(p_D)$. This also holds for fewer than two sites, with total correlation zero. Take $B=4A^2$.
\end{proof}

\subsection{Consequences of the estimate}

\begin{proof}[Proof of Theorem~\ref{th:limits}]
For a sharp sequence, \eqref{eq:split} gives $J=o(T(p))$. All entropies are bounded on the fixed alphabets. Along any convergent subsequence, \eqref{eq:hell} forces the limiting output to be a product. Thus $T(Q)\to0$ and $T(p)\to0$ since $c>0$. The limiting input is a product too.

Let $D$ consist of the sites with some missing letter under the limiting law. Outside $D$ a common positive lower bound holds eventually. Divide \eqref{eq:quant} by $T(p)$ and use $T(p_D)\le T(p)$ to obtain $c\le c_D$. Hence $D$ contains a maximizing set.

Conversely take such a set $S$. Use a missing letter at each of its sites to record the rare bit when it is one. When it is zero draw independently from the target marginal there. Use the target marginals independently elsewhere. This converges to the given product and is sharp by the observation after \eqref{eq:hide}. Smooth each law sufficiently little for full support, keeping the error in the ratio tending to zero.

To bound $c_\eps$, take $D=\varnothing$ in \eqref{eq:quant} and write $K=B(2+n\log(1/\eps))$. By \eqref{eq:split},
\[
         T(Q)\le K\big(cT(p)-T(Q)\big),\qquad
         c-c_\eps\ge c/(1+K).
\]
For the opposite bound take $u=\eps$ on a maximizing set. Give the rare event a single letter at each selected site and use a uniform draw among the remaining letters otherwise. Use uniform marginals outside the set. For small $\eps$ all marginal atoms meet the floor. By \eqref{eq:hide} the lost fraction is at most $nH(w)/((|S|-1)\log(1/\eps))$.
\end{proof}

\section{The full time profile}\label{sec:time}

Consider the discrete evolution $p_{m+1}=R_wp_m$ and the continuous equation
\begin{equation}\label{eq:flow}
                     \dot p_t=R_wp_t-p_t .
\end{equation}
The clock rate in this normalization is one. Write $C(t)$ for the supremum of $T(p_t)/T(p_0)$ over inputs with $T(p_0)>0$, using $t=m$ in discrete time. For nonempty $A\subseteq V$ put
\[
 b_A=\Pp\{A\text{ lies in a single block of }P\},
 \qquad z_A(t)=
 \begin{cases}
      b_A^m & \text{in generation }m,\\
      \exp[-t(1-b_A)]& \text{in continuous time}.
 \end{cases}
\]
Use $b_A^0=1$.

\begin{theorem}\label{th:time}
At each time in the respective model,
\begin{equation}\label{eq:finite}
 C(t)=\max_{|S|\ge2}\frac{1}{|S|-1}
             \sum_{\substack{A\subseteq S\\|A|\ge2}}(-1)^{|A|}z_A(t).
\end{equation}
The smallest base in a discrete bound $C(m)\le b^m$ is $c$. In continuous time the largest $a$ with $C(t)\le e^{-at}$ for all $t\ge0$ is
\begin{equation}\label{eq:rate}
 a=1-c=\min_{|S|\ge2}\frac{\E k_P(S)-1}{|S|-1}
    =\inf_{p_0>0,\ T(p_0)>0}\frac{-\left.\frac{\dd}{\dd t}T(p_t)\right|_{t=0}}{T(p_0)} .
\end{equation}
Here $p_0>0$ means positive mass on every word.
\end{theorem}

\subsection{Ancestral partitions}

Start from the block $V$. In each generation refine every current block by a fresh independent partition of law $w$ restricted to that block. In continuous time let each block instead ring at rate one independently and refine when it rings, with trivial refinements allowed. There are at most $n$ clocks. Write $P_t$ for the partition obtained and $w_t$ for its law.

The classical representation \citep{BBS,BB} is
\begin{equation}\label{eq:rep}
                 p_t=R_{w_t}p_0 .
\end{equation}
Indeed, conditioning on the first split of the ancestral block leaves independent histories on its parts. Restriction commutes with the dynamics, since each nonempty restricted block has its own fresh split or clock. This gives the recursion in discrete time. In continuous time conditioning on the first ring gives for the right side of \eqref{eq:rep}, denoted by $\mu_t$,
\[
 \mu_t=e^{-t}p_0+\int_0^t e^{-(t-s)} R_w\mu_s\,\dd s .
\]
This continuous function solves \eqref{eq:flow} and uniqueness follows from local Lipschitz continuity of the polynomial vector field.

While $A$ remains together it is exposed to just one ancestral split per generation, or one rate-one clock. Each attempt preserves it with probability $b_A$. Once separated it cannot reunite. Thus $z_A(t)$ is its probability of being together. Inclusion-exclusion within each block, then summation over blocks, gives
\[
        \E k_{P_t}(S)=
          \sum_{\varnothing\ne A\subseteq S}(-1)^{|A|+1}z_A(t).
\]
Since every singleton has probability one, \eqref{eq:finite} follows from Theorem~\ref{th:sharp} applied to $w_t$. For an independently randomized observation time one averages the $z_A$ before taking the maximum, provided the time is hidden.

\subsection{Two different rates}

For the continuous process the chance of two or more rings by time $t$ is $O_n(t^2)$. Thus for each candidate $S$,
\[
    \E k_{P_t}(S)=1+t(\E k_P(S)-1)+O_n(t^2).
\]
Taking the finite maximum gives $C(t)=1-at+O_n(t^2)$ with $a=1-c$. The semigroup property implies $C(s+t)\le C(s)C(t)$, since product laws are fixed. Subdividing time into equal pieces proves $C(t)\le e^{-at}$. The expansion proves optimality. In discrete time iteration gives the bound and the first generation proves optimality.

On a positive input $p$ the initial loss rate is
\begin{align}
 -T'(0)
   &=\E\big[\KL(p\Vert p^P)+\KL(p^P\Vert p)\big]\notag\\
   &=T(p)-T(R_wp)+\KL(R_wp\Vert p). \label{eq:diss}
\end{align}
For the first identity differentiate with marginals fixed and use that $p$ and $p^P$ integrate $\log p^P$ equally by their common block marginals. The second follows by expanding the logarithms. Thus the infimum in \eqref{eq:rate} is at least $a$. If it were larger, the differential inequality would give a strictly better exponential on every positive input, since $p_t\ge e^{-t}p_0$. By continuity and density this would hold for all inputs at each fixed time, a contradiction. This proves Theorem~\ref{th:time} without exchanging a supremum and a derivative.

For large times let $d=\min_{i\ne j}(1-b_{\{i,j\}})$. A single pair and the bound of repeated uses by the number of colliding pairs give
\[
                  e^{-dt}\le C(t)\le \tfrac n2 e^{-dt}.
\]
Indeed a block meeting $S$ in $j$ sites contributes at most $\binom j2$ repeated uses. The exponent agrees with the pair estimate of \citet[Theorem 1.13]{CP} in the two-parent case. It can exceed $a$. With independent fair choices of two parents, $d=1/2$ whereas $a=(1-2^{1-n})/(n-1)$, as also follows from Section~\ref{sec:tag}.

\lead{The square.}
At generation $m\ge1$, write $x=(3/5)^m$ and $y=(2/5)^m$. Only pairs can still be together in a common block. The best pair, any triple and the whole square give $x,(x+y)/2,2(x+y)/3$, respectively, in \eqref{eq:finite}. At $m=1$ the full set wins, while at $m=2$ a row wins. Thus $C(2)=9/25<(2/3)^2$.

The switch also occurs in continuous time. Put $y=e^{-t/5}$. The best pair, each triple and the full square give
\[
      y^2,\qquad (y^2+y^3)/2,\qquad (2y^2+2y^3-y^5)/3 .
\]
The triple cannot beat the best pair. The full value minus the best pair is $y^2(1-y)(y^2+y-1)/3$. Thus for positive times the switch is at $5\log((1+\sqrt5)/2)$.

\lead{Computing all changes of maximizer.}
For rational partition probabilities the full profile has an effective finite description. In continuous time choose a common denominator $M$ of the $b_A$. Every candidate in \eqref{eq:finite} is a rational polynomial in $e^{-t/M}$. Isolate the real roots in $(0,1)$ of all nonzero pairwise differences by standard univariate root isolation. Compare at the roots and between them, keeping identical candidates tied. This gives all maximizing subsets at every time, with breakpoints specified as $-M$ times logarithms of algebraic numbers.

In discrete time compare separately at zero. For positive generations any difference is a sum of rational multiples of $b^m$ with $0<b\le1$. Group equal bases and drop zero coefficients. Unless the result vanishes identically, the largest remaining base determines its eventual sign. Search for the first generation where the absolute value of that term exceeds the sum of the absolute values of all smaller terms. It stays dominant thereafter. Apply this to every pair and evaluate earlier generations exactly. Neither procedure requires a bound on the spacing of distinct coefficients.

\lead{Quantum systems.}
Theorems~\ref{th:sharp} and~\ref{th:time} also hold for density matrices on finite tensor factors of dimensions at least two, with von Neumann entropy, partial traces and tensor products. In \eqref{eq:rate} use positive definite states. Indeed strong subadditivity \citep{LR} gives normalized submodularity and Lemma~\ref{lem:static} requires no monotonicity. Entropy concavity and product additivity give the upper bound, and diagonal states give sharpness. The ancestral representation is unchanged. Differentiating the exponential bound gives the instantaneous lower bound and positive diagonal states give the matching infimum. The update is defined using supplied independent copies. It makes no assertion about copying an unknown state or preserving an external memory.

\section{One tagged lineage}\label{sec:tag}

Suppose that at each split every site independently chooses a parent according to a common probability vector $(p_1,\ldots,p_d)$, now denoting parent weights, with $d\ge2$ and all entries positive. Equal choices form a block. Put
\[
 \Pp(J=j)=p_j,\quad X=-\log p_J,\quad
 h=\E X,\quad v=\operatorname{Var}X,\quad b=\E X^2.
\]
Let $Z$ be the sum of independent copies of $X$, with $m$ summands in discrete time or an independent Poisson number of mean $t$ in continuous time. Set $W=e^{-Z}$.

\begin{theorem}\label{th:tag}
The full site set maximizes \eqref{eq:finite}. With the number of sites indicated by a subscript, the coefficient is
\begin{equation}\label{eq:occ}
 C_n=\frac{n}{n-1}\E\left[1-\frac{1-(1-W)^n}{nW}\right].
\end{equation}
Let $\Phi$ be the standard normal distribution function. For fixed parent weights and $n\to\infty$ the following limits hold.
\begin{enumerate}
\item For unequal weights in discrete time, if $(mh-\log n)/\sqrt{mv}\to x\in\mathbb R$, then $C_n\to\Phi(-x)$.
\item In continuous time, if $(th-\log n)/\sqrt{tb}\to x\in\mathbb R$, then $C_n\to\Phi(-x)$, including for equal weights.
\item For equal weights in discrete time, if $n/d^m\to a\in[0,\infty]$, then $C_n\to G(a)$, where
\[
             G(a)=1-\frac{1-e^{-a}}{a},\qquad G(0)=0,\quad G(\infty)=1.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Grow the full tree of possible parents, including unused branches. In continuous time give each leaf its own clock, replacing it by $d$ leaves at each ring. This process is nonexplosive. For example, stopping when the leaf count first reaches or exceeds $M$ gives expected stopped count at most $e^{(d-1)t}$ by the rate of increase and Gronwall's inequality. Let $M$ tend to infinity.

Conditional on this tree, each site independently chooses a leaf, with weights $w_j$ given by the products along paths. A tagged site selects a leaf with probability $w_j$, so its leaf weight has the size-biased law. Along that line the successive parent choices are independent, and so are the rate-one waiting times in continuous time. The weight therefore has precisely the law of $W$ above.

For any $s$ sites the conditional expected number of occupied leaves is
\[
                       B_s=\sum_j [1-(1-w_j)^s].
\]
The increments decrease and $B_1=1$. Thus $(B_s-1)/(s-1)$ decreases with $s\ge2$, proving the maximizing assertion after averaging. Size bias evaluates $(n-\E B_n)/(n-1)$ as \eqref{eq:occ}. No symmetry is assumed of the initial data.

Let $G_n(z)=1-[1-(1-z/n)^n]/z$ for $0<z\le n$. The first two union bounds for $n$ trials with success probability $z/n$ give
\begin{equation}\label{eq:tails}
    \max(0,1-1/z)\le G_n(z)\le \min(1,z/2).
\end{equation}
At $z=nW$, the bracket in \eqref{eq:occ} is therefore within $e^{-L}$ of $\1_{\{Z<\log n\}}$ outside the strip $|Z-\log n|\le L$. In either normal limit take $L\to\infty$ more slowly than the standard deviation. The ordinary central limit theorem makes the strip probability tend to zero. For continuous time apply it to the compound Poisson sums in independent unit intervals, with mean $h$ and variance $b$ per interval. The remaining interval has bounded second moment. The random count accounts for the raw second moment in the scaling.

For equal weights in discrete time $W=d^{-m}$ deterministically. The endpoint limits follow from \eqref{eq:tails} and the interior limits by substitution in $G_n$.
\end{proof}

\lead{Near equal weights.}
There is a continuous interpolation of the discrete profiles. Allow a sequence of positive weight vectors on the same $d$ letters tending to uniform, and attach subscripts $n$ to their moments. Suppose
\[
      mh_n-\log n\longrightarrow x\in\mathbb R,\qquad
      mv_n\longrightarrow \sigma^2<\infty .
\]
Then for a standard normal $N$,
\begin{equation}\label{eq:bridge}
                   C_n\longrightarrow \E G(e^{-x-\sigma N}).
\end{equation}
Indeed the centered single-step log weights tend uniformly to zero. If $\sigma>0$ this implies the Lindeberg condition, so the centered sum converges in law to $\sigma N$. If $\sigma=0$ use its variance directly. Hence $nW$ converges in law to $e^{-x-\sigma N}$. The bounded $G_n$ converge uniformly on compact subintervals of $(0,\infty)$ to $G$, proving \eqref{eq:bridge}. If instead $mv_n\to\infty$, the same Lindeberg argument and the strip estimate give the first normal profile with varying moments.

For two equal weights in discrete time, $n=2^m$ gives the limit $1/e$. In continuous time the entropy fraction has its transition at $(\log n)/\log 2$. The location $2\log n$ in \citet[Theorem 1.3]{CLL} concerns total variation for balanced binary data. The finite-product analysis of \citet{KS} likewise concerns total variation. Here inputs with arbitrarily small initial dependence are essential to the supremum.

\section{Verification and contributions}

The companion for this paper is \href{https://github.com/joshnunley/recombination-entropy/tree/v2.0.0}{\texttt{recombination-entropy}, version 2.0.0}. Its proof map lists the Lean statement behind each result and gives a replay command. The proofs use only Lean's three standard axioms and assume no result of another paper.

\lead{One update.}
Lean proves Lemma~\ref{lem:static} for every normalized submodular function and Theorem~\ref{th:sharp} as an exact supremum on any finite alphabets with at least two letters, also over strictly positive inputs. It also proves the balance \eqref{eq:split}, the bound \eqref{eq:hide}, the invariance under recoverable randomization at the sites and the example with two fair bits.

\lead{Limits.}
Theorem~\ref{th:limits} and Lemma~\ref{lem:quant} are proved completely, including the limits reached with full support.

\lead{Time.}
Theorem~\ref{th:time} is proved in discrete and continuous time, with existence and uniqueness for \eqref{eq:flow}, the representation \eqref{eq:rep} and both forms of the loss rate \eqref{eq:diss}. The proofs cover the large-time bounds, hidden random observation times and the square. For the changes of maximizer they give the polynomial form of the candidates, the finitely many breakpoints and the stability of the dominance test. The Lean proof of \eqref{eq:rep} differentiates the law of the ancestral partition, defined through its generator, in place of conditioning on the first ring.

\lead{Independent parents.}
Theorem~\ref{th:tag}, the bounds \eqref{eq:tails}, the limit \eqref{eq:bridge} and the remarks on two equal weights are proved. Lean obtains \eqref{eq:occ} from the moments of $W$ and does not construct the tree of possible parents.

\lead{Quantum systems.}
Theorems~\ref{th:sharp} and~\ref{th:time} are proved for density matrices, with total correlation defined as the sum of the one-site entropies minus the joint entropy. Strong subadditivity is derived there from the spectral theorem.

Running times, the correctness of the companion program and the comparisons with other work, including those on total variation cutoff, are not formalized. The exact rational examples are separate diagnostics, and no theorem depends on them.

\lead{Contributions.}
Joshua Nunley directed the research. OpenAI Codex (GPT-6) contributed extensively to the mathematical arguments, literature review, manuscript, Lean proofs and verification. Claude (Anthropic) formalized the parts added to the companion after version 1.0.0 in Lean (38 of 82 modules), working from the written proofs by Codex, which also wrote the remaining modules. Model review is separate from human checking.

\end{document}